\documentclass[10pt]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}\usepackage{lmodern,microtype}
\usepackage[letterpaper,margin=1.06in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,xcolor}
\usepackage{graphicx}
\definecolor{inkteal}{HTML}{00655F}
\newcommand{\plate}[3]{\begin{figure}[htbp]\centering
  \includegraphics[width=\linewidth]{figures/#1.pdf}%
  \caption{\small #2}\label{#3}\end{figure}}
\usepackage[colorlinks=true,linkcolor=inkteal,citecolor=inkteal,urlcolor=inkteal]{hyperref}
\hypersetup{pdftitle={Sparse wiring and the direction of motion from clockless exposures},pdfauthor={Mark Gladden - Astra 6.2}}
\newtheorem{thm}{Theorem}[section]\newtheorem{lem}[thm]{Lemma}\newtheorem{prop}[thm]{Proposition}
\newcommand{\E}{\mathbb E}\newcommand{\T}{\mathbb T}\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\,\mathrm d}\newcommand{\Oc}{\mathcal O}
\DeclareMathOperator{\Var}{Var}\DeclareMathOperator{\dist}{dist}
\title{Sparse wiring and the direction of motion\\ from clockless exposures}
\author{Mark Gladden - Astra 6.2\\[2pt]\small EQP.ai research laboratory}\date{}
\begin{document}\maketitle
\begin{abstract}
A stationary exposure records where a diffusion went, not the order of its visits. We study how much its direction of motion is nevertheless constrained by local interactions. In a network of at least \(d+2\) labeled phases, restrict both truth and competitors to smooth drifts with at most \(d\) parents per site and known unit diffusivity. At one fixed duration, exact means and variances on all synchronous masks of width at most \(d+2\) generically identify the forward generator if a weak component has at least \(d+2\) sites. If all components are smaller, the generic ambiguity is simultaneous stationary reversal. A marginal-score identity screens unknown parents; independent coordinates can transfer an orientation or supply a reversible short-lag reference. We give sharp worst-case width obstructions and separate population identifiability from testing costs. For a calibrated diffusion with two separated shear lobes, spatial bandwidth, measurement precision and persistence of the recorded time direction produce distinct exponential or polynomial shutter costs. For a sinusoidal shear of frequency \(n\), the same eight positive photon channels first distinguish its phase at factorial order \(\lfloor n/2\rfloor+1\) with directed arrival order, but at order \(n\) modulo reversal with unordered counts. These are results for specified stationary experiments, not uniform performance guarantees for sparse-network inference.
\end{abstract}
\section{What can a still exposure remember?}
Two independent rotors turn at signed speeds \(sa\) and \(rb\) with Brownian jitter. Each single-site exposure looks exactly the same when its rotor turns backwards. Even two simultaneously acquired \emph{separate} histograms fail to discriminate the signs: the two random histograms are independent. A camera collecting their joint histogram can tell whether the rotors turn together. It compares the occupation powers of the phase sum and difference. For small speeds the difference has mean proportional to \(srab\). Nothing is tracked in time. The common shutter makes relative motion observable (Figure~\ref{fig:support}B).

The question changes when the wiring is unknown. A plausible inverse prescription is to square the conditional mean current on a patch. It fails: conditioning introduces a hidden density-score variance. We instead extract a difference of quadratic terms from oscillatory occupation probes. On a proposed support it has a testable algebraic form. A graph permitted by that test still has to explain how signs propagate across independent blocks. Sections~\ref{sec:data}--\ref{sec:blocks} distinguish the two issues. Sections~\ref{sec:finite}--\ref{sec:clock} ask what the answer costs in calibrated testing experiments. The final example shows that the number of arrivals needed is a joint property of the motion and the camera.

Finite-time empirical density and current fluctuations have been analyzed by Dieball and Godec~\cite{DG}. Stationary conditional independences of diffusions constrain their interaction graphs~\cite{Boege}. Schwank and Drton~\cite{SD} prove a density-based uniqueness result under sufficient $s$-concavity and with directed two-cycles excluded; in our equivariant family even the full stationary density is invariant to a common added speed. Partial spatial observation of transition probabilities, as in Albeverio and Marinelli~\cite{AM}, retains an ordered lag. Full-state occupation identifiability modulo reversal is a close comparator: Pemmasani~\cite{Pem} identifies finite chains from their entire stationary occupation law at one time, allowing additional block reversals in special cases. Its introduction reports a diffusion covariance result in a companion work, not a finite-duration sparse-mask theorem in that paper. We do not require such an inverse as an input. Our fixed-duration projected experiment and competitor degree limit are essential distinctions, not claims of priority for time-reversal ambiguity.

\plate{support-and-signs}{\textbf{Two distinct identification tasks.} (A) A proposed support containing a site $i$ and candidate parent $a$ is tested with two outsider phases, not by assuming an edge from $j$. (B) For two calibrated, independent rotors with small nonzero speeds, a synchronous joint exposure distinguishes the relative sign; reversing both rotors preserves the law. This cartoon does not imply that every large-component model is identifiable.}{fig:support}
\section{The sparse population experiment}\label{sec:data}
Let \(X\in\T^N=(\R/2\pi\mathbb Z)^N\) have generator \(L=\Delta+b\cdot\nabla\), with independent Brownian noises of variance rate two and smooth real drift. Its coordinates are labeled, oriented and even under reversal. Row \(b_i\) may use \(x_i\) and at most \(d\) other sites. A permission graph constrains the true drifts but is not supplied to the inverse. Normalized Haar is the reference measure. The smooth stationary density \(\rho>0\) is unique. Write \(r=\nabla\log\rho,\ u=b-r\); \(b^*=r-u\) is the stationary-reverse drift. For each mask \(P\) and smooth real \(w\) on it we observe the exact mean and variance of
\[
 \Oc_P(w)=T^{-1}\int_0^T w(X_P(t))\dd t
\]
at a known deterministic \(T>0\), over stationary restarts. Different masks need not share a realization. Within a readout the phases enter the same function \emph{before} integration. Means identify the marginal \(\rho_P\). Polarization recovers bilinear second moments on the same mask.

\begin{lem}[The observable quadratic]\label{lem:symbol}
For \(0\ne m\in\mathbb Z^P\), pad \(m\) with zeros outside \(P\). The experiment determines
\[
 K_P(m)=\E_\rho[(m\cdot b)^2-2(m\cdot b)(m\cdot r)\mid X_P].
\]
If row \(i\) is local on \(P\), \(K_P(e_i)=b_i^2-2b_i\,\partial_i\log\rho_P\).
\end{lem}
\begin{proof}
Let \(Q=|m|^2,\ D_m=m\cdot\nabla,\ H=2D_m+m\cdot b\). For real smooth \(g(x_P)\) put \(f=e^{ikm\cdot x}g\) and let \(V_k\) be \(T/2\) times the sum of the occupation variances of its real and imaginary parts. For \(f_0=f-\E f\) and \(B=-L\) on centered functions, integrating the two time orders in the covariance gives
\[
 V_k=\Re\langle f_0,[B^{-1}-T^{-1} B^{-2}(1-e^{-TB})]f_0\rangle_\rho .
\]
The stationary Dirichlet form and weighted Poincar\'e inequality bound the inverse. Conjugating by the carrier gives \(Qk^2-ikH-L\); in \(B^{-1}f_0\) the first three amplitudes are \(g/Q,\ iHg/Q^2,\ Lg/Q^2-H^2g/Q^3\), at orders \(k^{-2},k^{-3},k^{-4}\). Recursively cancel the residual through order \(k^{-7}\), center each smooth quasimode and apply the bounded inverse. Oscillatory means decay to arbitrary order by integration by parts. Repeating gives leading amplitude \(g/Q^2\) for \(k^4 B^{-2}f_0\); positive-time propagation smooths the end term. Odd orders have imaginary amplitudes. Thus
\begin{align}
 V_k&=\frac{\E g^2}{Qk^2}+\frac{A_m(g)}{k^4}+O(k^{-6}),\nonumber\\
 Q^3 A_m(g)&=-Q\E|\nabla g|^2-4\E[gD_m^2g]-\E[g^2 K_P(m)]-Q\E g^2/T.\label{eq:symbol}
\end{align}
Here \(\E[gLg]=-\E|\nabla g|^2\) and integration by parts in \(gH^2g\) cancels the differentiated drift. The remainder is for a fixed model. Taking \(\frac43 k^4(V_k-4V_{2k})\) isolates \(A_m(g)\). The marginal removes all terms except \(\E[g^2K_P(m)]\). Polarization and positivity determine its smooth density. Integrating the full score conditionally gives \(\E[r_i\mid P]=\partial_i\log\rho_P\).
\end{proof}
Writing \(r_{P,i}=\partial_i\log\rho_P\), \(K_P(e_i)+r_{P,i}^2=\E[u_i^2\mid P]-\Var(r_i\mid P)\), which need not be positive. When \(b_i\) is local on \(S\subset P\) this becomes \((b_i-r_{P,i})^2\). The regression of \(K_P\) on \(r_{P,i}\) conditional on \(S\) has slope \(-2b_i\) wherever the conditional variance is positive. For known constant diagonal diffusivities the scalar calculation instead uses \(r_i=D_i\partial_i\log\rho\) and leading symbol \(D_i k^2\). Leading unweighted powers can identify \(D_i\). The graph-generic results below use unit diffusivities.

\section{Recovering an unknown graph and its direction}\label{sec:graph}
\begin{thm}[One duration]\label{thm:gen}
Suppose \(N\ge d+2\). Fix a directed permission graph of in-degree at most \(d\). In its smooth drift space, or its subspace invariant under a common rotation of all phases, a residual set of truths has the following fiber among \emph{all} smooth drifts of degree at most \(d\), using all masks of width at most \(d+2\). If any weak component has size at least \(d+2\), the fiber is \(\{L\}\). Otherwise it is exactly \(\{L,L^*\}\). The identified object is a generator fiber: a singleton gives its active directed graph; two distinct generators need not have the same active graph. Time reversal always preserves the data. In the singleton case, it cannot produce a distinct admissible sparse drift.
\end{thm}
\begin{proof}
\emph{Support screen.} Test each \(i\in S,\ |S|\le d+1\), using \(P=S\cup\{j\}\) for every \(j\notin S\). At the same \(x_S\) fix two distinct, preassigned \(j\)-phases. Write \(K_\ell,r_\ell\) for the corresponding \(K_P(e_i),r_{P,i}\), and \(D=r_1-r_0,\ E=K_1-K_0\). Any competitor row \(t(x_S)\) satisfies \(K_\ell=t^2-2r_\ell t\), so
\[
 R=E^2+4r_0DE-4K_0D^2=0,\qquad t=-E/(2D)\quad(D\ne0).
\]
It is the competitor's own density which integrates to the measured score. Every superset of the true parents with \(i\) passes. For a set omitting an allowed \(j\to i\), take \(q=x_i-x_j,\ p(q)=1+a\cos(q-\phi),\ 0<a<1\), \(b_i=(2p'+J)/p,\ b_j=0\) and all other rows zero. The density is \(p(q)\) by the stationary equation on the difference circle. The roots of each quadratic are \((2p'+J)/p\) and \(-J/p\). Shift \(\phi\) so the values of \(p\) differ at the two slices. At large \(J>0\) the two root sets are disjoint and \(R\ne0\). Along any affine line of smooth drifts the normalized stationary solution depends locally analytically: on zero-mass Sobolev perturbations the stationary adjoint is an elliptic isomorphism, by its one-dimensional positive stationary kernel, constant backward kernel, and Fredholm index zero. Use a Neumann series at regularity high enough for point evaluation. Interpolation to the witness gives an open dense nonzero test for each omitted set. Intersect the finitely many tests and open dense active-edge conditions.

\emph{Sign through a weak path.} Suppose \(S\) contains the true parents but misses part of the weak component of \(i\). Follow a simple path \(0=i,1,\ldots,\ell=j\) up to its first outsider. Orient each edge in an allowed direction, with receiving vertex \(h_a\). On this path take background constants \(c\) and add \(\alpha_a\cos(k_a\cdot x)\) to row \(h_a\), with \(k_a=p_a(e_a-e_{a-1})\) and \(p_a\) alternating \(1,2\) backwards from \(p_\ell=1\). Other sites are independent. For a subset \(E\) of edges let \(k_E=\sum_{a\in E}k_a,\ z_a=ic\cdot k_a\). The multilinear density coefficient at \(k_E\) obeys
\[
 u_\varnothing=1,\qquad (|k_E|^2+\textstyle\sum_{a\in E}z_a)u_E
 =-\frac{i}{2}\sum_{a\in E}(k_E)_{h_a}u_{E\setminus\{a\}} .
\]
Independence of the incidence frequencies fixes every Fourier sign. The log-density coefficient is the sum over partitions with weights \((-1)^{|\pi|-1}(|\pi|-1)!\prod_{A\in\pi}u_A\). Put \(z_a=-|k_a|^2-2k_{a-1}\cdot k_a+t,\ k_0=0\) formally. At \(t=0\) the denominator is \(2\sum_{a\in E,\ a>1,\ a-1\notin E}p_{a-1}p_a\). Only nonempty prefixes have a vanishing denominator of their own. A nonprefix coefficient can inherit poles from earlier prefixes in the recursion; count the vanishing denominators along each insertion chain. In \(u_{[1,\ell]}\) only insertion order \(1,\ldots,\ell\) contributes \(\ell\) poles. At step \(a\) its numerator component is \(p_a\), \(p_{a-1}-p_a\), or \(-p_1\) at the first left end. None vanishes. A proper partition has at most \(\ell-1\) poles, since only the part containing 1 can have prefixes. The rational coefficient is nonzero and thus nonzero for some real \(c\): independent \(k_a\) span all imaginary \(z_a\) without singularities. Differentiation in coordinate 0 multiplies by \(-ip_1\); the endpoint harmonic is one, so its values differ at the two slices. No other endpoint charge has this same interior frequency, by common-shift invariance.

All interiors are in \(S\) so the coefficient survives marginalization. The trigonometric polynomial is nonzero a.e.\ on \(S\). Analyticity in finitely many \(\alpha_a\)'s and Fubini give a witness with \(D\ne0\) a.e. Interpolating to it gives density of the a.e.\ property in each graph space. It is \(G_\delta\), since the zero-set measure equals \(\inf_j\int e^{-jD^2}\). Intersect over the finitely many site/support comparisons. The true and rival rows both equal \(-E/(2D)\) a.e., hence everywhere. This covers every allowed superset, not merely the minimal support. Every row of a component larger than \(d+1\) is fixed.

\emph{Synchronizing the signs.} In a product truth, a competitor row on \(S\) cannot depend outside its own true block \(C\). On its own mask both \(K_S(e_i)\) and \(r_{S,i}\) depend only on \(S\cap C\); at fixed \(x_{S\cap C}\) a connected torus maps continuously into at most two roots. Thus the competitor also factors. On a complete small block its density and \(u_i^2\) are known. For \(j\) in a different component and \(g=g(x_C)\), apply~\eqref{eq:symbol} to \(m=e_i-e_j\) and \(e_i+e_j\). The equal lengths cancel envelope and shutter terms. Factor the blocks and integrate the reference score to zero:
\[
 2\lim_{k\to\infty} k^4(V_{e_i-e_j}-V_{e_i+e_j})
 =\E_C[g^2 u_i]\nu_j,\qquad \nu_j=\E b_j .
\]
Both powers use the same \(k,g\). The reference site's parents need not be measured. Simultaneous nonzero \(\nu_j\) is open dense by line interpolation to nonzero constant speeds. A known large block fixes the signed field on all small blocks. If all are small, \(N\ge d+2\) ensures at least two. Comparing products forces a constant ratio of competing currents at each site, necessarily \(+1\) or \(-1\) by the squares. Integration ties ratios across blocks, and the complete multipartite comparison graph is connected. Both simultaneous signs occur: each small block can accommodate every reversed row and stationarity makes occupations invariant under complete reversal.
\end{proof}

Width is not total work. A direct screen needs up to \(N\sum_{\ell=0}^d \binom{N-1}{\ell}(N-1-\ell)\) support--outsider comparisons. For estimation on a specified valid support and spectator patch, a finite-resolution guarantee needs lower bounds on marginal density and conditional spectator-score variance, bounded sufficiently many drift derivatives and degrees in and out, and diffusivities in a fixed positive interval. This is not a quantitative test of an unknown support: uniformly rejecting wrong supports would additionally need separation of their population residuals from zero. To avoid graph-size dependence from the spectral gap use \(F_T(B)=\int_0^T(1-t/T)e^{-tB}\dd t\), with \(F_T(B)B^2=B-(1-e^{-TB})/T\). A local quasimode for \(B^2\) uses only finitely many rows. Shifting paths by \(h(t/T)e_i\) changes only the row and its children in the Girsanov factor. Its fixed-order derivatives have bounded moments from the local bounds; differentiation of the shifted terminal characteristic function bounds end and centering terms to arbitrary fixed order. Truncate \(\rho_P,\rho_PK_P\) in Fourier modes, polarize using bounded trigonometric envelopes, then use the two-carrier statistic at fixed cutoff. Bias \(O_J(k^{-2})\) tends to zero, and sufficiently many independent bounded samples control its error. Floors on density and contrast stabilize the final division. No such margin follows from residual genericity. When all rows are recovered, stationarity and two integrations by parts also express the entropy-production rate through local fields:
\[
 \sum_i \E u_i^2 = \sum_i \E(b_i^2+\partial_i b_i).
\]
Indeed \(\sum_i\E(b_i-r_i)r_i=0\) by stationarity tested against \(\log\rho\), and \(\E(b_i r_i)=-\E\partial_i b_i\). This is a consequence for the specified all-even, unit-diffusivity model.

\paragraph{Why a connected graph need not be an anchor everywhere.}
Take a one-parent cycle of length \(N\ge4\), \(q_i=x_i-x_{i-1}\), \(b_i=h_i(q_i)\), each edge active. Its reverse belongs to the opposite cycle precisely when the means \(m_i=\int h_i\) (normalized circle measure) coincide. For common \(m\), put \(H'_i=h_i-m,\ \rho\propto\exp(\sum H_i/2)\). Then \(r_i=(h_i-h_{i+1})/2,\ u_i=(h_i+h_{i+1})/2\). Both \(\operatorname{div}u\) and \(u\cdot r\) telescope. The reverse is \(-h_{i+1}(q_{i+1})\). Conversely, shift invariance gives a reversed row \(g_i(q_{i+1})\); commutation of mixed derivatives of \(\log\rho\) gives \(g_i'=-h_{i+1}'\), and integrating \(\partial_i\log\rho\) over \(x_i\) fixes \(g_i=-h_{i+1}+m_{i+1}-m_i\). For \(\tilde h_i=h_i-m_i\) the stationary equation reduces to \(\sum_i(m_i-m_{i-1})\tilde h_i(q_i)=0\). Nonconstant edge functions have distinct nonzero Fourier lines, so all \(m_i\) coincide. This tests canonical reversal only. Equivariance also implies that adding the same constant speed to all rows preserves the entire invariant density, not generally their exposure variances.

\section{How much of an independent factor must be seen?}\label{sec:blocks}
Here a block is a set of coordinates with autonomous joint dynamics, independent of the other blocks at stationarity; individual coordinates in a block need not be autonomous. A nonzero winding served as a generic sign reference in Theorem~\ref{thm:gen}. The following result removes that hypothesis for small independent blocks.
\begin{thm}[Observation width for products]
Suppose the truth splits into at least two blocks, all of size at most \(s=\min(N,d+1)\). Among arbitrary smooth \(d\)-parent competitors the fiber at width \(\min(N,2d+2)\) is exactly \(\{L,L^*\}\), a singleton at equilibrium. When just one block of size \(q\) is irreversible, \(\max(s,q+1)\) suffices; for \(q=1\) width \(s\) suffices.
\end{thm}
\begin{proof}
The own-mask quadratic in Theorem~\ref{thm:gen} forces every rival to respect the independent blocks, without any genericity. On complete small blocks the stationary marginals then agree. Carrier polarization within each block recovers \(uu^\top\); across two complete blocks it recovers all \(u_i(x_C)u_j(x_D)\). With at least two irreversible blocks, fixing a nonzero current at one point fixes the relative sign on every other block, then back on the first. At equilibrium the squares vanish. For a single one-dimensional active block stationary flux is constant, so its sign cannot switch.

With one active block \(C\) of larger dimension, equality of squares alone permits a sign to switch across a flat zero. Choose a site \(j\) in an independent reversible block. Its full generator and stationary law are common to both competitors by the preceding argument. For cutoff \(M\) take a smooth real \(\psi(x_j)\), of unit norm in the block law, orthogonal to every full-block eigenfunction of \(-L\) below \(M\). There are only finitely many such constraints on an infinite-dimensional space. Its correlation is a positive mixture \(c_M(t)=\sum_{\lambda\ge M}a_\lambda e^{-\lambda t}\). No autonomous single-site generator is assumed. The polarized second moments of \(f\psi,g\psi\) on \(C\cup\{j\}\) therefore give the integral kernel of the symmetrized transition density,
\[
 \int_0^T(T-t)c_M(t)\,
 \frac{\rho(x)p_t(x,y)+\rho(y)p_t(y,x)}{2}\dd t ,
\]
up to known factors and centering. Here densities and the free heat kernel use the same reference measure. Off the cut locus divide by the integral with the free heat kernel and the same gate. For one exponential gate the normalized weight concentrates at short times, with minimizer \(t=|x-y|/(2\sqrt\lambda)\) in \(\lambda t+|x-y|^2/(4t)\). The small-time off-cut heat ratio is \(\exp(\int_{[x,y]} b\cdot\dd z/2)\) in the oriented direction~\cite{Mol}. The symmetrized ratio tends to
\[
 \sqrt{\rho(x)\rho(y)}\cosh\!\left(\tfrac12\int_{[x,y]}u\cdot\dd z\right).
\]
A positive mixture takes convex averages of the individual ratios weighted by their positive denominators, so has the same limit as \(M\to\infty\). This is a uniqueness argument with arbitrarily small signals. Along a line of unit direction \(v\), differentiate \((\int_a^b u\cdot v)^2\) at both endpoints to obtain \(-2(u(a)\cdot v)(u(b)\cdot v)\). This identity holds even at a vanishing integral. If two nonzero open sign regions were glued with opposite signs, choose an off-cut pair connecting them with neither projection orthogonal to its displacement: each orthogonality set has empty interior in the product, by fixing its relevant endpoint. The cross product would change sign. Consequently there is only one global choice.
\end{proof}
Without a spectator, the outer product still suffices on a connected complement of the infinitely flat zero set: at a boundary approached by both sign choices all current derivatives must vanish by smoothness. This need not cover a general isolated smooth active block.

\paragraph{Sharp masking.}
On a \(q\)-site block with \(2\le q\le d+1\), pick an integer vector \(m\) with every entry nonzero and \(\sum m_i=0\); use the same drift \(\sigma a\sin(m\cdot x)\) in every row. Haar is stationary and entropy production is \(qa^2/2\). Translation of any \emph{unmeasured} \(x_j\) by \(\pi/m_j\) negates the drift and fixes the whole measured path. Its proper projections are therefore reversible, even in time order. For two maximal such blocks ($d\ge1$, with room for two blocks of size $d+1$), width \(2d+1\) cannot tie their signs, whereas \(2d+2\) can. More generally, with every possible row-support mask and any extra masks, form a graph on these blocks by joining pairs fully present in one mask. The fiber has \(2^k\) elements for \(k\) connected components. Indeed, testing a competing row on a mask missing a true site forces its square equal to the positive constant \(a^2/2\), hence the row constant, contradicting its varying measured full-block square. Thus the full block is present. On it smoothness through regular zeros forces one constant sign per row, and polarization forces it to agree across rows. Joint full-block measurements link signs within a clique. Flipping any component preserves each measured occupation law: every proper piece is independently reversible and all fully visible pieces are either unchanged or reversed together. Adding a co-oriented bias replaces the common row by \(\sigma[a\sin(m\cdot x)+e]\); a touched block with \(e>0\) now counts as visible even when incomplete, by its winding. Squaring still fixes a smooth row up to one sign (zeros have finite order), and cross-current measurements tie visible signs. Untouched and unbiased proper pieces impose no constraint.

\paragraph{A four-channel detector.}
For independent \(A,B\), take two smooth functions \(f_C,g_C\) on each observed piece. The determinant
\[
 W=\Oc(f_A f_B)\Oc(g_Ag_B)-\Oc(f_Ag_B)\Oc(g_Af_B)
\]
has mean \(T^{-2}\int_0^T(T-t)d_A(t)d_B(t)\dd t\), where \(d_C(t)=\E[f_C(0)g_C(t)-g_C(0)f_C(t)]\). This follows by splitting the integration square into two time orders. The products use the same shutter realization, or their means may be reconstructed by polarization of variances on the joint mask. They do not give either lag on its own. For a matched copy, the integrand is a square. For unlike blocks, use \(f=p\cos(kx_i),\ g=p\sin(kx_i)\) and the analogous pair in \(B\). Then \(4Tk^4\E W\to J_AJ_B,\ J_A=\int p^2 u_i\dd\rho_A\), with analogous \(J_B\). One way to calculate the constant is to combine the carriers: \(W\) is a quarter of the difference of the squared powers of the difference and sum carriers with joint envelope \(p_Ap_B\). In~\eqref{eq:symbol} the mixed derivatives of that envelope integrate by parts and complete the product of the two weighted currents. This can distinguish zero-winding but nonzero local currents; it requires no universal finite bandwidth.

For the calibrated two-block sinusoidal family, define \(v_C(P)=0\) for an absent block, \(e_C\) for a proper visible piece, and \(\max(a_C,e_C)\) for a complete block. Let \(G=\max_P v_A(P)v_B(P)\). For uniformly bounded amplitudes, fixed shapes and fixed \(T>0\), the optimal number of independent clean frames at fixed error is \(\asymp_T \max(1,G^{-2})\), or infinity if \(G=0\). At short \(T\) the order is \(\max(1,(TG)^{-2})\) uniformly. To see the converse, express the two oriented projected laws on a piece as \((1\pm h_C)\mu_C\). Simultaneous reversal averaging gives \(1\pm h_Ah_B\) on the product, so the triangular information is proportional to \(\int h_A^2\dd\mu_A\int h_B^2\dd\mu_B\). Comparing the ordered paths by Girsanov, after shifting a missed phase to flip the sine, bounds each factor by \(CTv_C^2\). Conditional affinity tensorizes even with adaptive mask selection. For achievement use the determinant on a maximizing mask. For winding take the two quadratures of \(kx_i\); for complete-block shear take \(\cos((ke_i+m)\cdot x),\cos(kx_i)\). At \(k=1\), short-lag slopes per strength are \(1,1/2\) respectively. Integration gives mean of order \(GT^2\), whereas subtracting one frozen endpoint in each antisymmetric factor gives second moment \(O(T^2)\). At fixed longer \(T\), use a sufficiently high common \(k\): in the charge-\(k\) ladder the diagonal heat semigroup has decay at least \(e^{-k^2t/q}\); a bias contributes a scalar phase and the shear a bounded nearest-mode shift of size \(ka\). Rescale \(t=v/k^2\) in the Duhamel series. The first odd term in each lag is its slope times \(kt\,e^{-k^2t}\); subsequent terms divided by the relevant strength are smaller by \(O(1/k)\) on bounded \(v\), with the heat tail integrable uniformly at bounded amplitudes. Thus \(Tk^4|\E W|/G\to c_Ac_B/4\), \(c_C=1\) or \(1/2\), as appropriate. The constants need not be practical. For two size-\(q\) blocks with \(a_A=a_B=1\) and common small \(e>0\), fixed-duration costs are infinite at width one, order \(e^{-4}\) at widths \(2,\ldots,q\), \(e^{-2}\) at \(q+1,\ldots,2q-1\), and bounded thereafter.

\section{Three calibration experiments}\label{sec:finite}
Throughout, a cost \(N_{\rm fr}\) denotes the number of independently restarted physical shutters needed to distinguish two specified alternatives (or a specified finite class) with both errors at most \(0.1\). Constants may depend on the calibration. We never substitute these costs for a rate in Theorem~\ref{thm:gen}.

For the rotors in the introduction, the difference between the squared moduli of \(\Oc(e^{i(X-Y)})\) and \(\Oc(e^{i(X+Y)})\) has exact mean
\[
 \frac{4sr}{T^2}\int_0^T (T-t)e^{-2t}\sin(at)\sin(bt)\dd t .
\]
This follows from the characteristic function of a Gaussian increment. At fixed \(T\) it equals \(srab(c_T+O_T(a^2+b^2))\) with \(c_T>0\). Bounded measurements give \(O_T((ab)^{-2})\) frames. On the stronger full-path observation modulo simultaneous reversal the sign likelihoods relative to driftless paths are
\[
 \ell_\pm=e^{-(a^2+b^2)T/4}\cosh[(a\Delta X\pm b\Delta Y)/2],\qquad
 \E_0(\ell_+-\ell_-)^2=4\sinh(a^2T/2)\sinh(b^2T/2).
\]
The second identity follows because the lifted null increments are independent \(N(0,2T)\). The negative-arm likelihood is bounded below, so the one-frame KL is \(O_T(a^2b^2)\). Tensorization proves sharpness.

For a weak unknown edge take independent Brownian phases \(Y_j\), \(1\le j\le p\), exactly one pushing \(dX=a\sin Y_J\dd t+\sqrt2\dd B\). Instantaneous snapshots are Haar. The bounded cross power \(\Re(\overline{\Oc(e^{iX})}\Oc(e^{iX}\cos2Y_j))\) has zero mean for decoys and \(C_Ta^2+O_T(a^4)\), \(C_T>0\), for the true parent. For the latter, condition on \(Y\), average the uniform carrier phase and expand the cosine of the integrated shear over a lag. The linear term vanishes while the quadratic term pairs \(\sin Y_u\sin Y_v\) with the second harmonic, giving a negative Fourier coefficient multiplied by the negative cosine Taylor coefficient. Its lag integrals have strictly positive heat factors. Independent trials and a union bound give \(O_T(a^{-4}\log p)\) with parallel same-run two-site channels. Modulo reversal the Girsanov density is the mixture of the two signs. Conditional on \(Y\) the null stochastic integral against \(dX\) is Gaussian; its symmetrized likelihood has chi-square at most \(\cosh(a^2T/2)-1\). Fano's inequality against the no-edge reference gives the matching order for \(p\ge4\). One pair per run does not have this parallel acquisition cost.

Finally consider \(q_i=x_{i+1}-x_i\) on a ring \(N\ge7\), \(b_i=sc_0+\epsilon(f_h(q_i)-g_h(q_{i-1}))\). The ordered pair of waveforms is \((\sin q,\sin 2q)\) at \(h=1\), exchanged at \(h=-1\). Assume \(c_0>0,\ 0<c_0T<\pi,\ 0<\epsilon\ll1\) and known \(|c_0|\). The two bounded channels
\[
 D=\Im\{\overline{\Oc(e^{ix_{i+1}})}\Oc(e^{ix_i})\},\qquad
 H=\Oc(\cos(q_i+2q_{i+1})-\cos(2q_i+q_{i+1}))
\]
give \(\E D=sh\epsilon C+O(\epsilon^2)\), \(\E H=h\epsilon^2/24+O(\epsilon^3)\), where \(C=(2T^2)^{-1}\int_0^T(T-t)t e^{-t}\sin(c_0t)\dd t>0\). For the first coefficient the semigroup insertion joining the two neighboring carrier modes contributes the lag factor \(te^{-t}\), multiplied by the common rotation phase. For the second, write \(\log\rho=\mathrm{const}+\epsilon U+h\epsilon^2 V+O(\epsilon^3)\). The antisymmetric source for \(\Delta V\) on consecutive bonds is \((\sin u\sin2v-\sin2u\sin v)/2\). Since the Laplace eigenvalue of \(\cos(mu+\ell v)\) is \(-2(m^2+\ell^2-m\ell)\), the coefficients of the two indicated cosines are \(1/24,-1/24\); the symmetric \(U,U^2\) parts drop out. Sign testing therefore needs order \(\epsilon^{-2}\) shutters if \(h\) is known, \(\epsilon^{-4}\) if not. For the lower bounds compare a forward model with a reversed opposite-speed model. At the same \(h\) their drifts differ by \(O(\epsilon)\); with the opposite handedness the first-order term agrees because \(\partial_i U=(f_++g_+)(q_i)/2-(f_++g_+)(q_{i-1})/2\). The two densities agree to first order as well. Initial-density KL and the squared-drift Girsanov term then give \(O(\epsilon^2)\) or \(O(\epsilon^4)\) one-frame KL, also on forgetting order. For matched single-harmonic profiles exchanging couplings and reversing the uniform speed can instead give exact twins. A finite-order perturbative signal in the mixed ring is not a stability claim for arbitrary waveforms.

\section{Separated currents: a price for seeing the crossing}\label{sec:split}
We now fix a different inverse problem. On two circles with independent standard Brownian drivers \(B,C\), start \((X,Y)\) in Haar and consider
\[
 \mathrm dY=\sqrt2\dd B,\qquad \mathrm dX=(h_1(Y)\pm h_2(Y))\dd t+\sqrt2\dd C .
\]
The \(h_i\) are smooth and positive in the interiors of two disjoint closed support arcs and zero outside them. All alternatives, gains and phase origins are calibrated. Let \(\delta>0\) be the shorter gap, \(w=\delta^2/4\), and \(p_T\) the probability of a path visiting both arcs during the shutter. Under time rescaling \(s=t/T\), Schilder's rate is \(I(\gamma)=\frac14\int_0^1|\dot\gamma|^2\dd s\) on absolutely continuous lifts (infinity otherwise), with free starting position. Every crossing has action at least \(w\) by Cauchy--Schwarz; traversals ending just inside each support approach it. Thus \(T\log p_T\to-w\). Flatness of a lobe at its boundary can affect prefactors, not this exponent. We compare the relative sign, not a shear with its global negative (Figure~\ref{fig:crossing}).
\newpage\plate{crossing-and-readout}{\textbf{Rare visits and instrument design.} (A) The arrow spans the shorter phase gap of width $\delta$, with crossing exponent $w=\delta^2/4$; this unwrapped sketch is not a sample path or a plot of the shear amplitudes. (B) A split instrument has separate averages; a mixed mask weights the carrier by the side coordinate at the same instant. The displayed mixed mask is one member of the eight-mask bank, not a claim about one mask alone.}{fig:crossing}

\paragraph{Which readout receives the rare signal?}
Absent a visit to the second lobe the paths have the same law. On visiting only the second lobe the alternative laws agree after simultaneous reversal of the hidden \(Y\) path and the carrier movie. Both events are reversal invariant. Any time-unordered joint measurement therefore has common mass at least \(1-p_T\): \(\liminf_{T\downarrow0}T\log N_{\rm fr}\ge w\). The simple carrier square \(\Oc(\cos X)^2\) has conditional mean difference, minus versus plus,
\[
 d_T(\gamma)=2\int_{s<t}e^{-T(t-s)}
 \sin\!\left(T\int_s^t h_1(\gamma)\right)
 \sin\!\left(T\int_s^t h_2(\gamma)\right)\dd s\dd t .
\]
Averaging the uniform carrier phase and Gaussian increments proves the formula. It is nonnegative at short \(T\), zero without a crossing, and at least \(cT^2\) on fixed tubes spending time in both interiors. Hence its mean has log cost \(w\). The bounded statistic gives sample exponent at most \(2w\). Even the stronger \(X\)-movie with randomized global orientation cannot do better: conditional on \(Y\), the translated Brownian likelihood has uniformly bounded second moment under the Brownian null by the Cameron--Martin formula, while a fixed positive mass of hidden paths stays in a gap and gives the common null law. The signed difference of the two laws thus has null \(L^2\) norm \(O(p_T)\), and one-frame chi-square is \(O(p_T^2)\). In contrast, observing the carrier square and same-frame lobe averages can gate out all noncrossings. For example retain the square only when both doses exceed fixed small positive thresholds. On a tube starting inside one lobe, spending positive time there and later spending positive time inside the other, the gate fires for sufficiently small thresholds, preserving the lower bound on \(d_T\); its variance is \(O(p_T)\). First let \(T\to0\), then let the gate and penetration depths decrease. Two real joint localized readouts also attain \(w\): take the product of \(\Oc(h_1(Y)\cos X)\) and \(\Oc(h_2(Y)\cos X)\). This vanishes on every noncrossing path; each lobe supplies one endpoint weight inside the two time-ordered integrals. The carrier conditional cosine contrast has the same nonnegative sign after either time ordering. We do not give the test a crossing indicator. If the averages of the two lobe doses and the real carrier instead receive independent additive Gaussian noise, the clean exponent survives for \(\sigma_T=o(\sqrt T)\). Choose a threshold \(\tau_T\downarrow0\) with \(\tau_T\sqrt T/\sigma_T\to\infty\) and require both doses to clear it. The false-positive probability on a noncrossing is superexponentially small, whereas each fixed near-minimal interior tube is eventually retained. The independent square of the noisy carrier has the same common noise bias on either arm. For a fixed number of bounded time-unordered joint outputs, an independent, nondegenerate Gaussian noise floor precludes an exponent below \(2w\): after Gaussian convolution the crossing difference is \(p_T\) times two smoothed probability measures whose weighted squared-density difference is bounded by \(C_m\exp(C/\sigma_T^2)\) on bounded clean output range. For bounded \(\sigma_T\gg\sqrt T\) this factor is subexponential in \(1/T\). The real carrier average suffices for equality by its squared statistic. This is a sufficient readout, not a necessity theorem; constant masks, for example, are uninformative.

\subsection{A noisy side camera}
Let \(f:\T\to\R^m\) be fixed smooth and \(F(\gamma)=\int_0^1 f(\gamma_s)\dd s\). The split instrument supplies \(Z=F(\gamma)+\sigma_T\xi\) with standard independent Gaussian \(\xi\) and a simultaneous carrier average \(\Oc(\cos X)\), or, for a converse, the stronger \(X\)-movie shown forward or backward with a fresh, unobserved fair coin per shutter. This coin changes no time average. A faithfully directed movie is not covered by this converse. It does \emph{not} measure mixed functions of \(X,Y\). For \(\sigma_T/\sqrt T\to\kappa\in(0,\infty)\), set
\[
 J(z)=\inf_\gamma\left(I(\gamma)+\frac{|z-F(\gamma)|^2}{2\kappa^2}\right),\qquad
 K(z)=\inf_{\gamma\ {\rm crossing}}\left(I(\gamma)+\frac{|z-F(\gamma)|^2}{2\kappa^2}\right).
\]
\begin{prop}\label{prop:split}
For both instruments \(\lim T\log N_{\rm fr}=\alpha_f(\kappa)=\min_z[2K(z)-J(z)]\).
\end{prop}
\begin{proof}
Let \(\mu\) be the common law of \(Z\), \(\nu\) its crossing submeasure and \(p=\dd\nu/\dd\mu\). The common noncrossing sublaw cancels even conditional on \(Z\), since \(F\) is invariant under path reversal. Conditional Brownian translations have bounded fourth moments and bounded inverse second moments under the reference; Jensen preserves the needed bounds on mixing. At a given \(z\) the two carrier likelihoods differ by \(p(z)\) times a difference of two such mixtures. Cauchy--Schwarz in \(\int (\ell_+-\ell_-)^2/\ell_-\) gives \(H^2\le C\int p^2\dd\mu\), where \(H^2=\int(\sqrt{\dd P}-\sqrt{\dd Q})^2\). In the other direction use \(\Delta(Z)\Oc(\cos X)^2\) with \(\Delta(z)=\E[d_T\mid Z=z]\). Its mean gap is \(\int\Delta^2\dd\mu\), and the second moments are bounded by the same quantity. This implementable weight is calibrated from the alternatives, not from a supplied flag. Gaussian convolution of the small-noise path law has log-density cost \(J\), locally uniformly in \(z\): the Gaussian exponent is equicontinuous on compact sets of outputs since \(F\) is bounded. Restricting to crossing paths gives \(K\); for the lower bound approximate boundary touches by paths spending positive time in both interiors. The same argument works for the \(d_T\)-weighted submeasure, whose polynomial \(T^2\) factor on each such tube is immaterial. Gaussian tails and compact bounded feature range allow the complement of large output balls to be removed from the two ratio integrals. Their log costs coincide at \(\min(2K-J)\). Product affinity or the bounded-variance test converts these to the asserted fixed-error sample rate.
\end{proof}
Let \(\mathcal C=f(\T)\), and \(\mathcal M\) be the feature means of the constant-speed shortest-gap traversals, including both gaps if tied. A member \(m\notin\mathcal C\) has \(K(m)=w,\ J(m)>0\), giving strict gain below \(2w\) at every finite \(\kappa\). If \(\mathcal M\subset\mathcal C\), a crossing of energy \(w+e\) spends at least \(w/(w+e)\) of its time on a full gap transit. The \(L^2\) speed defect and the remaining path segments give \(O(\sqrt e)\) uniform distance from a shortest transit as \(e\downarrow0\). Thus \(\dist(F,\mathcal C)^2\le C e\) globally after increasing \(C\). Using a nearest static background in \(J\) and completing the square gives the lower bound \(2I-\dist(F,\mathcal C)^2/\kappa^2\) on the crossing objective. There is an exact plateau at \(2w\) for sufficiently large finite \(\kappa\). A single scalar side average always lies in its static interval and never beats \(2w\) here. The first cosine and sine together lie strictly inside their static unit circle on a shortest transit. They beat \(2w\) for every finite \(\kappa\), but \(\alpha_f>w\): equality would force a minimum-action transit and \(J(m)=w\), whereas shortening its displacement saves linear action at quadratic feature penalty.

More precisely \(\alpha_f=2w-G_f/\kappa^2+o(\kappa^{-2})\) with \(G_f=\max_z[\dist(z,\mathcal C)^2/2-\dist(z,\mathcal M)^2]\). On bounded output sets the background cost multiplied by \(2\kappa^2\) converges to squared distance to the static curve, and similarly the crossing excess to distance to shortest-transit outputs, by compactness of action sublevels. Minimizers in \(z\) are uniformly bounded by the Gaussian tail envelope. For first harmonics \(G_f=(1-r)^2,\ r=\sin(\delta/2)/(\delta/2)\). The background is exactly \(J(z)=(1-|z|)^2/(2\kappa^2)\) for all \(z\) iff \(\kappa\ge\sqrt2/\pi\). Indeed interval Poincar\'e gives \(I\ge\pi^2(1-|F|^2)/4\) and \((1-|z|)^2-|z-F|^2\le1-|F|^2\). Below the threshold test \(z=0,\ \gamma(t)=a\cos(\pi t)\); the excess over the static cost has quadratic coefficient \(\pi^2/8-1/(4\kappa^2)<0\). This threshold is not a formula for the minimizing crossing.

\paragraph{Exact electronics cannot replace missing spatial modes.}
For a fixed finite real-analytic \(Y\)-only bank, even exact readings alongside a globally randomized \(X\)-movie have \(\liminf T\log N_{\rm fr}>w\). Here are the ingredients needed to compare \emph{measures}, not just two paths with identical readings. Remove affine dependencies among the features. On the interior of a shortest transit \(p\), the vectors \(f'(p_s)\) span the remaining feature space: a constant linear combination on this interval is constant everywhere by analyticity. Select smooth interior variations \(v_l\) whose feature Jacobian is invertible. Move the endpoints inward by a small amount so the endpoint variation of action is strictly negative, and correct the feature by linear combinations of the \(v_l\) via the implicit function theorem. Since \(p\) has constant velocity, interior corrections have zero first variation of action. This gives a regular mimic with exactly the same features but action strictly below \(w\).

To use this gap with noiseless data, decompose Brownian noise along the selected finite Cameron--Martin directions and their independent orthogonal complement. On a sufficiently small uniform tube around each regular reference path, the finite-coordinate feature map has determinant bounded above and away from zero; after shrinking the tube it is uniformly injective in the chosen chart. For the cheaper smooth mimic its output submeasure dominates Lebesgue density on a fixed ball at least \(\exp[-(I_{\rm mimic}+\epsilon)/T]\) up to polynomial factors, by Cameron--Martin translation and restricting the complement and initial angle to a smaller tube. For the crossing tube an upper bound \(T^{-O(1)}e^{-(w-\epsilon)/T}\) on its output density follows by the same finite Gaussian change of variables and the Cameron--Martin exponential bound on a small tube about the straight lift. In the latter shift the reference velocity is constant, so the change-of-measure linear functional is controlled by the tube endpoints. There are finitely many minimizing transits. Outside their neighborhoods crossings have a strictly larger action. Bound \(\int(\dd\nu/\dd\mu)^2\dd\mu\) by the squared upper crossing densities divided by their locally cheaper backgrounds on the neighborhoods and by crossing mass on the remainder. Choosing \(\epsilon\) below the finite gaps proves the strict excess. This step would not follow from equality of exact path averages on a null set.

For one nonconstant analytic scalar, any crossing of finite action has mean strictly inside the static range. A slow sweep \(q_c(s)=c+\ell s\) can match its mean at arbitrarily small energy by varying \(c\), and has an interior variation with nonzero feature derivative. Apply the same local bounds on a finite cover of the compact crossing energy sublevel up to \(2w\) (smooth Cameron--Martin approximants for local cost bounds); the remainder costs at least \(2w\). The carrier alone attains \(2w\), so adding one noiseless analytic scalar leaves \(\lim T\log N_{\rm fr}=2w\). Projected small-noise densities and integrated angular harmonics also arise in~\cite{DFJV,MM}; here it is the ratio of a crossing submeasure to its background that controls testing. A fixed full Fourier bank of degree \(k\) therefore has a positive, degree-dependent gap above \(w\), even at perfect precision. For nested prefixes with exact readings or independent per-mode noise \(o(\sqrt T)\), the optimum tends to \(w\) iff \(k(T)\to\infty\). For sufficiency use two translated kernels
\[
 Q(y)=\left[\frac{\sin(My/2)}{M\sin(y/2)}\right]^{2p},\qquad
 p=\lceil2\log k\rceil,\quad M=\lfloor k/p\rfloor .
\]
They have degree at most \(k\) and unit peak. At distances exceeding \(2\pi/M\) the leakage is at most \(4^{-p}\); on a \(1/k\) neighborhood the value is bounded below. Center them just inside the facing lobe boundaries. A transit crossing both centers yields both average peaks of order \(1/k\) while a noncrossing path must miss one. The bounded-coefficient filters preserve the required noise scale at each fixed target degree. Fixed thresholds, then short shutters, then arbitrarily large fixed degree give sufficiency even for very slow divergence. The excess upper bound from this construction is \(O(\log k/k)\) at sufficiently small noise for each degree. Necessity uses a bounded-degree subsequence and the exact-bank lower bound. These statements concern split side measurements only.

\section{A fixed mixed optical bank}\label{sec:mixed}
Put \(W(x)=1-\cos x,\ H(x)=W(x)\sin x=W W'\). Fix eight real masks
\begin{equation}
 W(x)\{1,\cos y,\sin y,\cos2y,\sin2y\},\qquad
 H(x)\{1,\cos y,\sin y\}. \label{eq:bank}
\end{equation}
Every \emph{mixed} integral applies its mask before averaging. Alternative instruments measure its exact average, add independent \(N(0,\sigma_T^2)\) errors to each average, or count independent conditional Poissons with means \(\Lambda\Oc(g_i)\), \(g_i=1/2+f_i/8\in[1/4,3/4]\). \(\Lambda\) is a count scale \emph{per shutter}, not a flux per unit physical time.

\begin{thm}[Precision of a mixed camera]\label{thm:mixed}
For the separated-shear pair, exact averages of~\eqref{eq:bank} attain \(\lim T\log N_{\rm fr}=w\). With the stated electronics this limit equals \(w\) iff \(\sigma_T=o(\sqrt T)\); with the positive count channels it equals \(w\) iff \(T\Lambda\to\infty\). If \(T\Lambda\to0\) then
\[
 T\log N_{\rm fr}-2T\log^+(1/\Lambda)\longrightarrow 2w .
\]
If \(\sigma_T/\sqrt T\to\infty\), the analogous formula subtracts \(4T\log^+\sigma_T\). No exact critical-rate formula for the mixed camera is asserted.
\end{thm}
\begin{proof}
Choose interior points \(c_1,c_2\) just inside the facing endpoints, separated by \(d'>\delta\). Write \(q_i(y)=1-\cos(y-c_i)\). The measured vector contains linear combinations \(\Oc(W q_1q_2), \Oc(W q_j), \Oc(H q_j)\) for both \(j\). At the center given by the path from \((a,c_1)\) down to \((0,c_1)\), across to \((0,c_2)\), then up to \((a,c_2)\) at constant speed, the first defect is zero. Both masses are positive and each signed-to-unsigned mass ratio is \(3a/4+O(a^2)\), by integrating \(W(x)\sin x\) and \(W(x)\) along the positive branch. Its energy is \(I_*=(d'+2a)^2/4\). A path with the same output and zero defect is confined to \(x=0\) or either of the marked \(y\)-lines. Missing a lobe is impossible in a small output neighborhood: missing its support bounds the associated \(q_i\) away from zero, hence forces the defect to dominate the relevant positive mass.

The ratios require a positive excursion of height at least \(0.70a\) on each marked branch. If a branch lacks a positive endpoint, one of the two positive excursions must be traversed both ways. The total variation of motion on the graph is then at least \(d'+3(0.70a)>d'+2a\); wrong endpoint assignments are similarly excluded. Take the two tuning depths small and a length ceiling below \(\pi\), to fix lifts. For paths of admissible length the endpoints are positive on opposite branches; on the graph the controlled line integrals \(C_i=\int h_i(y)\dd x\) are the endpoint differences of \(x h_i(y)\). Their product is strictly negative irrespective of the order of traversal. Under the driftless law, averaging each likelihood with its global reverse, the gate contrast is the expectation of
\[
 2e^{-\int(h_1^2+h_2^2)\dd t/4}\sinh(C_1/2)\sinh(C_2/2).
\]
The currents in this proof are not observed. For stochastic paths use joint small-noise large deviations for the averaged features and endpoint currents: approximate the stochastic integrals by left Riemann sums; conditional on the \(Y\)-driver the error against the independent \(X\) Brownian motion is Gaussian with variance bounded by \(2T\int_0^1|h_i(Y)-h_i(Y_{\rm grid})|^2\dd s\). The Brownian modulus bound makes this approximation exponentially good as the grid shrinks. Contraction and compact action sublevels now preserve a strict excess over \(I_*\) for all wrong-sign paths in a small closed ball about the center. A smaller open tube about the template contributes the desired sign with cost at most \(I_*\); uniform fixed exponential moments and H\"older preserve the strict cost gap for the opposite sign. The gate count has variance bounded by the cost-\(w\) crossing probability on logarithmic scale. Hence its sample exponent is at most \(2I_*-w\). Send the geometric depths to zero \emph{after} the short-time limit. Gaussian or Poisson measurements whose fixed-radius error probabilities are superexponentially small on the \(1/T\) scale preserve the two nested gates. This proves achievement in the stated good-precision regimes.

Conversely, let \(I\) be joint path action in both coordinates and define \(J,K\) as above with a Gaussian output cost or \(\tau D(z\Vert F)\) for a positive Poisson profile, where \(\tau=\lim T\Lambda,\ D(z\Vert F)=\sum(z_i\log(z_i/F_i)-z_i+F_i)\). Bound the two densities below using unrestricted \(J\) and their crossing subdensities above using \(K\). The signed difference of the full densities is that of the crossing subdensities. Local uniform Laplace bounds and the Gaussian (or Poisson) tail give a sample-exponent lower bound \(\inf(2K-J)\); unlike the split experiment these subdensities can cancel. Contract the lifted \(Y\) path by \(1-s\) about its own mean. This saves \((2s-s^2)I_Y\) in action and changes the output by at most \(Bs\sqrt{I_Y}\), \(B=2\|\partial_y f\|_\infty/\pi\) for the vector of profiles in instrument units. Comparing with this cheaper path as background and completing the Gaussian square, or minimizing the Poisson divergence difference componentwise, loses at most \(vB^2s^2 I_Y\), where \(v=\kappa^{-2}\) or \(\tau/\min g_i\). Since \(I_Y\ge w\), optimizing gives the strict floor \(w[1+(1+vB^2)^{-1}]\). Adding noise or thinning gives the lower bound on bad subsequences as well.

For the sparse regime \(\Lambda\le1\), stationary single-profile means coincide. Relative to a reference product Poisson law with positive constant means, the mixture difference on \(j\ge2\) counts is bounded by \(C^{j+1}p_T\) times its \(\Lambda^j\) intensity scale. In sectors zero and one the constant and linear common terms cancel after expanding the no-other-events exponential, giving absolute differences \(O(p_T\Lambda^2)\). Positivity and factorial tails give \(\chi^2\le C p_T^2\Lambda^2\). A factorial square of the \(W\) count, divided by \(\Lambda^2\), has the calibrated count-mean-square contrast with crossing exponent \(w\) and variance \(O(1+\Lambda^{-2})\), giving the matching upper exponent. For larger \(\Lambda\) with \(T\Lambda\to0\), fix \(\tau>0\). Eventually \(\Lambda<\tau/T\), so thinning the critical-budget counts with retention probability \(T\Lambda/\tau\) produces the target experiment. Data processing transfers the critical lower bound to the target; let \(\tau\downarrow0\) to obtain \(2w\). For large electronic noise the first moment again cancels: the likelihood of a bounded shift relative to a Gaussian admits its constant and linear expansion in inverse scale, leaving \(O(p_T/\sigma_T^2)\) in weighted quadratic norm when \(\sigma_T\ge1\). The carrier square has variance \(O(1+\sigma_T^4)\). For intermediate \(\sqrt T\ll\sigma_T\le1\), comparison to arbitrarily large fixed critical \(\kappa\) suffices.
\end{proof}
The lower bound used an equilibrium restart. With a biased carrier start a first-order drifted mean can be visible without ever crossing the gap. Nor does the exact-bank result authorize replacing mixed integrals by products of separate integrals.

\section{When the recorder retains an arrow}\label{sec:clock}
Use exactly the same stationary two-lobe diffusion and positive eight profiles. Conditional on the rescaled path \(Z_s=(X_{Ts},Y_{Ts})\) on \(0\le s\le1\), channel \(i\) is now observed as a marked Poisson process of intensity \(\Lambda g_i(Z_s)\). If stamps are discarded, its count is precisely the instrument of Theorem~\ref{thm:mixed}. A physical shutter is independent of all other physical shutters; a recorder can impose shared random time orientations \emph{after} detection. Write \(m_j=\int h_j>0\).

\begin{thm}[Chronology and its memory]\label{thm:timing}
For complete faithful stamps, equal half-bins with channel counts, or the forward mark word alone, uniformly at small \(T\) and every \(\Lambda>0\),
\[
 N_{\rm fr}\asymp T^{-1}+(\Lambda T^2)^{-1}+(\Lambda^2 T^2)^{-1}.
\]
This also holds for one unknown, consistently reused orientation. For \(0<\Lambda\le1\), consider independent pairs of shutters, each pair with random orientation signs \(s,t\) independent of paths, equal means \(\eta\), and raw product mean \(\rho_{\!o}\). For any of the three timed readouts the squared Hellinger distance per pair satisfies
\[
 H^2_{\rm pair}\asymp h_{\rm even}+\eta^2\Lambda^2T^2+\rho_{\!o}^2\Lambda^4T^4,\qquad
 T\log(h_{\rm even}/\Lambda^2)=-2w+o(1).
\]
Here \(h_{\rm even}\) is the same readout's distance for one independently fair frame; constants are uniform over feasible bit laws and sparse budgets.
\end{thm}
\begin{proof}
Choose \(A=g_1\) and \(B=g_6\), the two carrier-only channels. Count distinct \(A\)-before-\(B\) pairs minus \(B\)-before-\(A\) pairs, normalized by \(\Lambda^2\); for two bins keep only cross-bin pairs. The resulting statistic \(U\) is odd under reflection and has mean \(qT(m_1\pm m_2)+O(T^2)\), with \(q=-1/384\) for rank or \(-1/512\) for halves. Indeed the short-lag derivative of the ordered \(A,B\) product is \(\langle A L B\rangle\). Its antisymmetric part uses the shear times \(\langle A\partial_xB-B\partial_xA\rangle=2\langle A\partial_xB\rangle=-1/64\), and the lag integrals on the ordered triangle are \(1/6\) and \(1/8\) respectively. The path-conditional mean varies by \(O(\sqrt T)\) in \(L^2\) from the zero frozen-state value. Compensated Poisson isometry for pairs using two distinct photons gives conditional variance \(O(\Lambda^{-1}+\Lambda^{-2})\); the single inverse power accounts for tuples sharing a photon. The resulting test gives the upper bound. For the globally unknown convention the magnitude of the empirical mean works: \(|m_1+m_2|-|m_1-m_2|>0\). It does not favor either global sign in a reversal-twin experiment.

For converse, the path KL from changing the bounded drift is \(O(T)\). Coupling common Brownian drivers, the pathwise channel changes are \(O(T)\); positivity of the intensities bounds the conditional Poisson KL by \(O(\Lambda T^2)\)~\cite{Les}. Marginalization cannot increase either bound. In the sparse regime the simplex density of an ordered word \(i=(i_1,\ldots,i_j)\) at \(s_1<\cdots<s_j\) is
\begin{equation}\label{eq:janossy}
 p_j(i,s)=\Lambda^j\,\E\left[e^{-\Lambda V}\prod_{r=1}^j g_{i_r}(Z_{s_r})\right],\qquad
 V=\sum_l\int_0^1 g_l(Z_s)\dd s .
\end{equation}
It is bounded below by \(e^{-6}\Lambda^j4^{-j}\). In sectors \(j\ge2\), telescoping the products and survival factor gives \(|\Delta p_j|\le C^{j+1}(1+j)T\Lambda^j\). For \(j=1\) the unweighted stationary first moment is identical; for \(j=0\) both \(1-\Lambda\E V\) terms agree. Bounding the remainders gives \(|\Delta p_0|+|\Delta p_1|=O(T\Lambda^2)\). Summing squared differences over words, with simplex volume \(1/j!\), gives \(H^2\le C\Lambda^2T^2\) for even the full directed stream. Tensorization proves necessity. Stationary rates do not imply identical singleton or empty probabilities.

For hidden bits write one arm's density as \(E_b+sO_b\), its even and odd parts. The pair density expands as \(E_b\otimes E_b+\eta(O_b\otimes E_b+E_b\otimes O_b)+\rho_{\!o}O_b\otimes O_b\). The physical sign probabilities \([1+(s+t)\eta+st\rho_{\!o}]/4\) must be nonnegative. In the even comparison, couple the two arms using the same \(Y\) and a fair drift sign independent of the path. On paths hitting only lobe 2, flip that sign in the other arm: the resulting sign is still conditionally fair and the two oriented laws couple exactly unless both lobes are visited. Thus in sectors \(j\ge2\) the full even density difference is bounded in magnitude by \(C^{j+1}p_T\Lambda^j\), with \(O(p_T\Lambda^2)\) at \(j<2\) by the common stationary first moment. The same argument for odd densities, comparing an oriented stream and its reverse by common Brownian drivers, replaces \(p_T\) by \(T\). Squared norms weighted by the positive product envelope in~\eqref{eq:janossy} are consequently \(O(\Lambda^2p_T^2)\) and \(O(\Lambda^2T^2)\). The even product itself can be compared directly by a square-root product bound in terms of \(h_{\rm even}\); for the odd terms the pair density has the same factorwise lower envelope for every feasible law. Alternatively compare even products first, and bound single- and double-odd changes using the common envelope and the triangle inequality for square roots. This yields the upper comparison by \(h_{\rm even}\) plus the two polynomial terms. Coarsening to rank or half-bins preserves the bounds by integration/Cauchy--Schwarz. The crossing lower bound follows from the total-count squared-carrier witness with exponentially sharp mean gap and the sparse factorial second moment. Together with the even upper estimate this gives the stated log cost of \(h_{\rm even}\).

For matching lower comparisons, independently randomize a recorded frame's direction to leave only its even law, use \(U\) on one frame for a gap of order \(\eta T\), or use \(U_1U_2\) on the pair. The product mean gap is \(\rho_{\!o}(4q^2m_1m_2T^2+O(T^3))\). Each \(U\) has second moment \(O(\Lambda^{-2})\) at sparse budgets; conditional on the bits the physical shutters are independent. The inequality \(|\Delta\E U|^2\le 2 H^2(\E_+U^2+\E_-U^2)\) applied to each witness proves the corresponding lower bounds.
\end{proof}

For faithful stamps as both \(T,\Lambda\to0\), the leading squared Hellinger coefficient, after dividing by \(\Lambda^2T^2\), is \(\sum_{ij}d_{ij}^2/(48S_{ij})\), where \(S_{ij}=\langle g_i g_j\rangle,\ d_{ij}=\langle g_i\,2h_2\partial_x g_j\rangle\). The two-click contrast is proportional to the elapsed lag; baseline densities tend to \(S_{ij}\) and the other sectors are lower order. Integrating over the simplex before squaring instead of after it leaves \(2/3\) of this coefficient for rank only. In contiguous bins of relative widths \(\ell_j\) the retained fraction is \(1-\sum_j\ell_j^3\), obtained by conditional averaging of the antisymmetric two-event lag under independent uniform times. Equal halves retain \(3/4\). These are information fractions, not exact fixed-error sample ratios.

At fixed physical flux \(\Lambda=\Phi T\) a known or globally consistent arrow costs order \(T^{-4}\). Fair bits shared only within pairs cost \(T^{-8}\), while a fresh independent fair bit per shutter costs \(\exp[(2w+o(1))/T]\). The latter two have identical one-frame laws. The fair-pair asymptotic is a statement at sparse per-shutter budgets; it is not a general detector-memory principle at arbitrary high flux.

\section{Which photon first sees a harmonic drift?}\label{sec:harm}
Keep the physical camera~\eqref{eq:bank} and Haar restarts. Replace the two lobes by the smooth shear \(b_\theta(y)=a\cos(ny+\theta)\), with known fixed integer \(n\ge2\), fixed \(a\ne0\) and registered spatial phases. Each model has zero mean current and the same dissipation. Translating the instrument is not an allowed nuisance. Two phases distinct modulo $2\pi$ give different drifts except at isolated $y$ values. A path need not visit two separated lobes for the phase to affect its photon statistics.

\begin{thm}[First informative coincidence]\label{thm:degree}
Put \(q=\lfloor n/2\rfloor+1\). For distinct fixed phases modulo \(2\pi\), the first phase-dependent directed factorial correlation at sufficiently short positive shutters has degree \(q\), and either directed stamps or forward rank has \(H^2\asymp\Lambda^qT^2\). For phases distinct modulo \(\pi\), the first degree is \(n\) for independently fair stamps, fair rank, or eight separate totals, each with \(H^2\asymp\Lambda^nT^4\). These bounds are uniform for \(0<\Lambda\le1\) at small \(T\), for each fixed calibration and pair. A phase shift by \(\pi\) produces identical fair or unordered laws at all budgets. At fixed physical flux the respective frame counts are \(\asymp T^{-(q+2)}\) and \(\asymp T^{-(n+4)}\). As \(T,\Lambda\to0\), totals and fair rank each retain the fraction
\[
 \frac{5n(n-1)}{5n(n-1)+4n+6}
\]
of leading fair-stamp squared Hellinger information.
\end{thm}
\begin{proof}
Consider a factorial word of \(j\) marks at specified distinct times, expanding the positive masks as sums of pure \(Y\)-Fourier terms. With charge \(S=\sum\ell_i,\ |\ell_i|\le2\), translating \(Y\) by \(2\pi/n\) forces \(n\mid S\) for a surviving term. Translation by \(\theta/n\) then gives the factor \(e^{-iS\theta/n}\). Under Haar, reversal sends \(b_\theta\) to \(b_{\theta+\pi}\). The fair mixture kills odd \(S/n\), and the counts are unchanged under reversing the stream. Thus fair words with \(j<n\) are phase independent. For directed words \(j<n/2\) is impossible by charge alone; for even \(n\) at equality the \(|S|=n\) term uses only frequency-two \(W\) masks. Reflecting \(X\) fixes every \(W\) but flips the drift, so this odd-charge contribution vanishes exactly.

At \(j=q\) build a directed word of \(q-1\) marks \(We^{ihy}\), \(h=2\) except for one \(h=1\) when \(n\) is even, followed by \(He^{iy}\). The summed charge is \(n\). Each complex mark is formed by weighting its two physical channels by $1,i$. In expanding their affine profiles, a term using an offset has maximal absolute total charge strictly less than $n$ for this word and so is phase independent. Thus the pure-word phase contrast, with its $8^{-q}$ factor, is measurable without signed photon intensities. At one generator insertion in the \(r\)-th time gap the diffusion preserves charge. The drift removes the \(n\) units with coefficient \(a e^{-i\theta}/2\), while the spatial integral is
\[
 \int W^r\partial_x(W^{q-1-r}H)\dd x
 =-r\int W^{q-1}(W')^2\dd x .
\]
All integrals here are normalized. The coefficient multiplying \(T\) is nonzero even after integrating the lags over the simplex, since \(\int\sum_{r=1}^{q-1}r(s_{r+1}-s_r)=q(q-1)/(2(q+1)q!)\). Bounded smooth semigroup remainders are uniform on this simplex. Summing over increasing tuples of distinct recorded events therefore gives a rank-measurable statistic with mean difference of order \(\Lambda^q T\) in an appropriate real projection. The total count is dominated by \({\rm Pois}(6\Lambda)\). Its \(2q\)-th moment restricted to counts at least \(q\) is \(O_q(\Lambda^q)\); the real statistic's second moment satisfies this same bound, with no independence assumption on overlapping tuples.

For the fair witness take \(W e^{2iy}\) in all \(n\) slots. Conditional on the independent zero-drift lifts \(U_i=X_0+\sqrt2 C(Ts_i),\,Y_i=Y(Ts_i)\), the two signs shift \(U_i\) by \(\pm D_i\), \(D_i=T\int_0^{s_i}a\cos(nY(Tu)+\theta)\dd u\). Average the two signs before expanding: the first derivative cancels, the zero-drift term has zero total charge, and the leading term is the displacement Hessian. Replacing \(U_i,Y_i,D_i/T\) by \(X_0,Y_0,a s_i\cos(nY_0+\theta)\) there costs \(O_n(T^{5/2})\) by Brownian maximal moments. With \(I_n=\int W^{n-2}(W')^2>0\), the Hessian has integrated diagonal \(-(n-1)I_n\), off-diagonal \(I_n\). The \(Y\) average is \(e^{-2i\theta}/4\). For the pure word the result is
\[
 -\frac{a^2 I_n}{8}e^{-2i\theta}Q(s)T^2+o(T^2),\qquad
 Q(s)=\sum_{i<j}(s_i-s_j)^2.
\]
The mark weights supply another \(8^{-n}\). The cube average of \(Q\) is \(n(n-1)/12>0\). Summing over all enumerations of distinct events is count-measurable: for counts \(K_c,K_s\) in the two second-harmonic channels the sum equals \(n![z^n](1+z)^{K_c}(1+iz)^{K_s}\). Project along the nonzero phase contrast. Its mean gap has order \(\Lambda^nT^2\) and its second moment is \(O_n(\Lambda^n)\). The moment-to-Hellinger inequality proves both lower bounds.

For the upper bounds apply~\eqref{eq:janossy} to either the directed or fair law. Write \((m,d')=(q,1)\) or \((n,2)\). Unweighted \(k\)-slot moment differences vanish for \(k<m\), and for every \(k\) are bounded by \(T^{d'}(k+1)^2 A^{k+1}\): couple the lifts with the same noises and use first derivatives of the mask product in the directed comparison, or symmetrized second derivatives in the fair one. Each drift displacement is \(O(T)\), uniformly in the slots. Expand the survival factor \(e^{-\Lambda V}\). Each extra power of \(V\) inserts one integrated physical mark and sums eight labels, with factorial denominator. At \(j<m\) all terms through \(m-j-1\) vanish; \(|\Delta p_j|\le C_m T^{d'}\Lambda^m\). At \(j\ge m\) one obtains \(T^{d'}\Lambda^j(j+1)^2 B^{j+1}\). Positivity \(p'_j\ge e^{-6}(\Lambda/4)^j\), simplex volume \(1/j!\), and the word sum give \(\chi^2=O(\Lambda^m T^{2d'})\). The bound survives dropping times. A vanishing low-degree factorial correlation does \emph{not} mean records with fewer than \(m\) counts never differ: absence of further photons contributes through the survival term.

Finally only \(j=n\) contributes to leading order for fair stamps in the joint small-\(T,\Lambda\) limit. For each mark word \(i\) the density contrast is \(\Lambda^n T^2[C_i Q(s)+o(1)]\) and the baseline is \(\Lambda^n[S_i+o(1)]\), \(S_i=\int\prod g_{i_r}\ge4^{-n}\). Only the extremal charge \(\pm2n\) varies; \(C_i\) depends symmetrically on the labels and is nonzero for some word by the witness. Squaring before marginalization gives a common positive coefficient times \(\E Q^2\), whereas removing times gives the same coefficient times \((\E Q)^2\). Further pooling permutations changes neither baseline-to-contrast ratio nor coefficient. The fraction is therefore \((\E Q)^2/\E Q^2\). For independent uniform \(s_i\), put \(X_i=s_i-1/2\); \(v=\E X_i^2=1/12,\ \mu_4=\E X_i^4=1/80\). Then \(Q=(n-1)\sum X_i^2-2\sum_{i<j}X_iX_j\),
\[
 \E Q=n(n-1)v,\qquad
 \Var Q=n(n-1)^2(\mu_4-v^2)+2n(n-1)v^2 .\qedhere
\]
\end{proof}

\plate{coincidence-orders}{\textbf{Effect of erasing the time arrow for a harmonic shear.} (A) Exact lowest phase-informative factorial degrees for $n=2,\ldots,8$; both coincide at $n=2$. Directed comparisons distinguish phase modulo $2\pi$ and fair or unordered comparisons modulo $\pi$. (B) Exact asymptotic fraction of fair-timestamp information retained by totals or fair rank as both $T,\Lambda\to0$. Points evaluate Theorem~\ref{thm:degree}, not measurements; they do not show a fraction of photons retained.}{fig:coincidence}
\paragraph{An operational reading.} Figure~\ref{fig:coincidence} displays the first few cases.
At \(n=4\) two directed marks have enough nominal spatial degree to reach the shear harmonic. They still cannot see it: the only extremal word uses an even carrier. Three directed marks suffice. With fair orientation, four marks and a second drift insertion are required. At fixed flux these are \(T^{-5}\) versus \(T^{-8}\) independent shutters, by product affinity. For \(n=2\) both first degrees are two yet erasing the arrow still costs two powers of \(T^{-1}\). At that frequency the unordered counts retain \(5/12\) of leading fair-stamp information; elapsed times matter even when direction has been completely lost. These examples neither estimate an unknown rapidly growing frequency nor address uncertainty about the optical coordinate register.

\section{Checks, interpretation and limits}
A finite Fourier forward calculation provides a check on a non-Markov patch. For \(b=(A(y),0,A(y)-2\kappa\sin(z-x),0)\), \(A=v+a\sin y\), the stationary density is uniform in \(x,y,w\) times \(p(z-x)\propto e^{\kappa\cos(z-x)}\). Only \(y\) drives the \(x\) row, but \(z\) supplies its score contrast. At \(v=1.2,\ a=.5,\ \kappa=.8,\ T=.8\), we use carriers 80 and 160. With the retained coordinates fixed at zero, we compare outsider phases \(0,\pi/2\) (for the \(z\) coordinate, relative to \(x=0\)). This gives maximum absolute resultants \(2.0942,.00541,2.1021,2.0942\) for empty, \(y\), \(z\), and \(w\) proposed extra-parent sets; the respective ideal limits are \(2.1025,0,2.1025,2.1025\). A false support can give a smaller residual at low frequency. In two independent interacting blocks, exact grid cross-field tests leave two global sign assignments out of \(65{,}536\), and one when anchored. Neither finite test proves continuum genericity.

Independent finite-state and coefficient checks also distinguish a factorial-order statement from a low-count likelihood statement. At \(n=3\), normalized amplitude one and phases \(0,\pi/2\), the empty-record probability difference has nonzero \(\Lambda^3 T^2\) coefficient \(-1/98304\). At \(n=2\) a positive grid approximation with the eight photon channels, summing the two-click Janossy densities \emph{with} survival, gives totals-to-fair-timestamps information ratios \(0.41035\) at \(T=\Lambda=.04\) and \(0.41437\) at \(T=\Lambda=.012\), compared with \(5/12\). This is a check on the normalization, not experimental validation or a convergence bound for the grid.

Related mathematical and optical work already studies sparse-mixture detection~\cite{Cai}, moment degree under hidden group actions~\cite{Band}, temporal symmetry in photon triple correlations~\cite{Triple}, and general likelihood theory for marked Poisson processes~\cite{Les}. Our first-degree calculation uses the calibrated shear and the actual positive masks. It cannot be transferred merely from moment matching in another noise model. Likewise the generic population result requires arbitrarily fine spatial information, and a single arbitrary smooth irreversible block with flat zeros and no spectator is not covered by the non-generic uniqueness theorem. A large weak component alone gives no uniform stability. No result gives an implementable universal shutter count for unknown sparse graphs.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text.
Mark Gladden directed the research at EQP.ai, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.2 assisted with mathematical derivations, literature analysis, critique, and manuscript preparation. Gemini Neon High provided an additional independent manuscript review. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}